\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\eps}{\varepsilon}

\title[Hardness of approximating the XY maximum energy]{Approximating the maximum energy of the XY model\\ within a factor of $0.947$ is NP-hard}
\author{Chris Ozols}
\date{December 26, 2026}

\begin{document}

\begin{abstract}
Kunal Marwaha and James Sud asked whether the XY model has a hardness of approximation bound analogous to the one for Quantum Max-Cut. For weighted XY, hardness above the Quantum Max-Cut threshold $\alpha_{\rm BOV}$ already follows by combining arguments of Hwang, Neeman, Parekh, Thompson and Wright, of Heilman and of Piddock. We found no source stating this consequence. We obtain a smaller factor from the first Fourier level. For every fixed $3/4+\pi/16<r\le1$ it is NP-hard to approximate the maximum energy over all quantum states within a factor of $r$, even on simple unweighted graphs. We use OpenAI's \emph{The Unique Games Theorem}, a recent preprint with a Lean proof. The unweighted gap has been checked in Lean with that theorem as a hypothesis and, in a separate project, with its proof included. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

Kunal Marwaha and James Sud ask the following question under ``Approximability of XY'' on the Open Questions page of the \emph{Quantum MaxCut Reference}~\cite{SM}.
\begin{quote}
Are there any hardness of approximability results for XY analagous to the $0.956$ barrier for QMC from \cite{HNPTW22}?
\end{quote}

We use the convention on their XY page. Let $G$ be a finite simple undirected graph with edge set $E$, nonnegative rational weights $w_{ab}$ and $W(G)=\sum_{ab\in E}w_{ab}>0$. Each edge is counted once. There is one qubit, a copy of $\mathbb C^2$, at each vertex. Put
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}0&-i\\i&0\end{pmatrix},\qquad
 H_G=\frac12\sum_{ab\in E}w_{ab}(I-X_aX_b-Y_aY_b).
\]
A subscript specifies the tensor factor on which a matrix acts, with the identity on the others. Write
\[
 Q(G)=\lambda_{\max}(H_G),\qquad \Lambda(G)=Q(G)/W(G).
\]
By the spectral theorem~\cite[7.31]{Ax} $Q(G)$ is the maximum of $\langle\psi,H_G\psi\rangle$ over all unit vectors in the tensor product. In an orthonormal eigenbasis the energy is the average of the eigenvalues weighted by the squared moduli of the coordinates. Mixtures give averages of energies. The tensor product of the vectors $(1,0)$ has energy $W(G)/2>0$. An approximation of factor $0<r\le1$ is a value in $[rQ(G),Q(G)]$. We allow a rational output with the small additive error specified below. We use explicit graphs, with a vertex list, an edge list and weights given by binary numerators and denominators, and measure time in the input bit length.

Put
\[
 \beta=\frac34+\frac{\pi}{16},\qquad B=\frac34\beta=\frac9{16}+\frac{3\pi}{64}.
\]
Our hardness input is Theorem~1.1 of OpenAI's \emph{The Unique Games Theorem}~\cite{UG}, a recent preprint with a Lean proof. Theorem~\ref{thm:main} also follows under the Unique Games Conjecture alone, since in the bipartite formulation of~\cite[Conjecture~11.2]{HNPTW22} one can take the common error to be the smaller of the two errors in Section~\ref{sec:planar}.

\begin{theorem}\label{thm:main}
For every fixed real $r>\beta$ there are rational constants $0<s<c$ with $s<rc$ for which it is NP-hard to distinguish
\[
 \Lambda(G)\ge c\qquad\text{from}\qquad\Lambda(G)\le s.
\]
The reduction from {\rm 3SAT} is deterministic and takes polynomial time. It gives simple graphs with unit weights, or with equal weights of sum one. For $r=0.947$ one can take $c=0.7499$ and $s=0.7100$.
\end{theorem}

The input is promised to satisfy one of the two inequalities. For $\beta<r\le1$ an $r$-approximation divided by $W(G)$ is at least $rc$ in the first case and at most $s$ in the second. Thus a rational output in $[rQ(G)-\eta W(G),Q(G)+\eta W(G)]$ suffices for any fixed $0<2\eta<rc-s$. Divide by $W(G)$ and compare with a fixed rational between $s+\eta$ and $rc-\eta$. This also makes sense at $r=1$ when $Q(G)$ is irrational.

\subsection*{Relation to earlier work}
With the same Unique Games input, the arguments of Hwang, Neeman, Parekh, Thompson and Wright~\cite{HNPTW22}, Heilman~\cite{Hei} and Piddock~\cite{Pid} together already give NP-hardness of approximating the maximum energy of weighted XY over all states within any factor above the Quantum Max-Cut (QMC) threshold $\alpha_{\rm BOV}$. We found no source stating this consequence for XY.

The QMC page of~\cite{SM} adds $-Z_aZ_b/2$ to the XY edge term, where $Z=\operatorname{diag}(1,-1)$. Hwang et al.~\cite[Theorem~11.3]{HNPTW22} use half this QMC term, which gives the same ratios. They prove hardness above $\alpha_{\rm BOV}$ for both product states and all states in QMC, assuming the Unique Games Conjecture and their vector-valued Borell conjecture. Heilman~\cite[Theorems~1.7, 1.8 and~2.1, Corollary~1.9]{Hei} proves the needed Gaussian inequality in ranks at least three and obtains the QMC and rank-$k$ ($k\ge3$) bounds under the Unique Games Conjecture.

For XY the product-state problem is rank-two Max-Cut, the optimization over planar spins in Section~\ref{sec:planar}. In the proof of~\cite[Theorem~11.3]{HNPTW22} the completeness assignment $(x_{\ell(v)},0,0)$ uses only one coordinate, so it works in the plane. Adjoining a zero coordinate to any planar assignment shows that the rank-three soundness bound applies. The minimizing correlation $\rho$ for $\alpha_{\rm BOV}$ lies in $(-0.5843,0)$, within the range of Heilman's rank-three inequality~\cite[Theorem~2.1 and (7)]{Hei}. Thus in our normalization the completeness and soundness bounds approach $c_0=(1-\rho)/2$ and $s_0=(1-F(\rho))/2$, respectively, with $s_0/c_0=\alpha_{\rm BOV}$ (Section~\ref{sec:comparison}). By continuity one may use a nearby rational correlation. For irregular games one samples the left vertex in proportion to its degree as in Section~\ref{sec:planar}, so each game edge is still marginally uniform.

In~\cite[Section~11]{HNPTW22} the choice of $\gamma$ in (48) involves the alphabet size $M$, which itself depends on $\gamma$. The authors' preceding bound $|S_v|\le2m/\delta$ allows one to use the fixed degree cutoff $m$ in place of $M$, so that one may take $\gamma<\eps\delta^2/(16m)$ before choosing $M$.

Adding $I/2$ to the XY edge term makes it positive semidefinite. We may therefore apply Piddock's construction~\cite[Theorem~2]{Pid} of replacing each vertex by many copies to transfer the planar gap to all states on a weighted graph. After rescaling and subtracting the shift, the loss per unit weight is arbitrarily small (Section~\ref{sec:copies}).

Here we improve the factor to $\beta=3/4+\pi/16<\alpha_{\rm BOV}$. We use the noisy cube construction of~\cite[Section~11]{HNPTW22}, which the authors trace to the Max-Cut reduction of Khot, Kindler, Mossel and O'Donnell. Our soundness argument at correlation $-1/2$ bounds the weight on the first Fourier level directly, without the vector-valued Borell inequality. We give a sharper estimate for the copies, preserve the factor on simple unweighted graphs and give a Lean proof of the unweighted gap (Section~\ref{sec:provenance}).

Theorem~C.4(3) of~\cite{HNPTW22} states hardness above the corresponding rounding ratio for every fixed rank under the Unique Games Conjecture. Although the statement lists only that assumption, we read it with the Borell hypothesis of their Theorem~1.2. Appendix~C omits the proof and refers to the argument for QMC, whose soundness bound (Theorem~10.1) assumes Conjecture~1.1.

Piddock~\cite[Theorems~1 and~3]{Pid} proves NP-hardness of approximation within some constant factor for unweighted QMC of bounded degree and APX-completeness of rank-$k$ Max-Cut for each fixed $k$. He points out the product-state XY consequence, with half our normalization. The rank reduction in his Lemma~1 adds a common term to the two bounds and does not give the factor $0.947$ for XY.

On the algorithmic side, Gharibian and Parekh~\cite[Corollary~5 and Theorem~6]{GP} give a product-state algorithm with a numerically evaluated ratio of $0.649$ for XY and an upper bound of $2/3$ on what product states can guarantee. Galatan~\cite[Theorems~1 and~2]{Gal} gives a randomized polynomial-time algorithm with expected energy at least $0.745Q(G)$, using blocks of one or two qubits. His Hamiltonian is twice ours. This is the best guarantee listed on the XY page of~\cite{SM}.

\section{A bound on the first Fourier level}\label{sec:cube}

Write $[M]=\{1,\ldots,M\}$ for an integer $M\ge1$, and let $x$ be uniform on $\Omega=\{-1,1\}^M$. Independently in each coordinate, let $y_i=x_i$ with probability $1/4$ and $y_i=-x_i$ otherwise. For a map $g$ from $\Omega$ to the closed unit disk in $\mathbb R^2$ put
\[
 a_i(g)=\mathbb E[x_i g(x)],\qquad
 A(g)=\sum_i\|a_i(g)\|^2,\qquad b(g)=\max_i\|a_i(g)\|.
\]

\begin{lemma}\label{lem:cube}
With this distribution and any such $g$, for every $t>0$ we have
\[
 \mathbb E\frac{1-g(x)\cdot g(y)}2\le\frac9{16}+\frac3{16}A(g),
 \qquad A(g)\le\frac\pi4+2t+\frac{4b(g)}{t^2}.
\]
\end{lemma}
\begin{proof}
The $2^M$ functions $\chi_S(x)=\prod_{i\in S}x_i$, $S\subseteq[M]$, form an orthonormal basis under uniform measure, since the product of two different ones contains a sign to the first power with mean zero. For $\widehat g(S)=\mathbb E[\chi_S(x)g(x)]$ we have
\[
 \sum_S\|\widehat g(S)\|^2=\mathbb E\|g(x)\|^2\le1,\qquad
 \mathbb E[g(x)\cdot g(y)]=\sum_S(-1/2)^{|S|}\|\widehat g(S)\|^2,
\]
by expanding both components and using $\mathbb E[\chi_S(y)\mid x]=(-1/2)^{|S|}\chi_S(x)$. Write $a_i=a_i(g)$, $A=A(g)$ and $b=b(g)$. Off the singletons the multipliers are at least $-1/8$, so the last sum is at least $-A/2-(1-A)/8$. This proves the first bound.

Put $L(x)=\sum_i a_i x_i$. Then $A=\mathbb E[g(x)\cdot L(x)]\le\mathbb E\|L(x)\|$. To estimate this mean, let $Z_i$ be independent standard real normal variables, independent of $x$, and put $\phi(v)=(\|v\|^2+t^2)^{1/2}$. Differentiating three times gives
\[
 D_h^3\phi(v)=-\frac{3(v\cdot h)(\|h\|^2\phi(v)^2-(v\cdot h)^2)}{\phi(v)^5},
 \qquad |D_h^3\phi(v)|\le 3\|h\|^3/t^2.
\]
Indeed $|v\cdot h|\le\phi(v)\|h\|$ and $\phi(v)\ge t$. Replace each $x_i$ in turn by $Z_i$. Given the other summands with sum $v$, expand $\phi(v+ua_i)$ to second order at $u=0$. The terms through degree two agree in expectation since both choices of $u$ have mean zero and variance one. Integrating the third derivative bound three times gives an absolute remainder at most $|u|^3\|a_i\|^3/(2t^2)$. The two expected bounds sum to at most
\[
 \frac{\|a_i\|^3}{2t^2}(1+\mathbb E|Z_i|^3)\le\frac{2\|a_i\|^3}{t^2},
\]
since substituting $s=z^2/2$ in the normal integral gives $\mathbb E|Z_i|^3=2\sqrt{2/\pi}$. As $\|v\|\le\phi(v)\le\|v\|+t$ and $\sum_i\|a_i\|^3\le bA\le b$, we obtain
\[
 \mathbb E\|L(x)\|\le\mathbb E\|L(Z)\|+t+2b/t^2.
\]
The covariance $\sum_i a_i a_i^\top$ has eigenvalues $\lambda_1,\lambda_2\ge0$ of sum $A$. In an orthonormal eigenbasis~\cite[7.29]{Ax} the two coefficient rows of $L$ are orthogonal, of lengths $\sqrt{\lambda_j}$. By rotation invariance of the normal density,
\[
 \mathbb E\|L(Z)\|=\mathbb E\sqrt{\lambda_1 N_1^2+\lambda_2 N_2^2}
 \le\sqrt{A/2}\,\mathbb E\sqrt{N_1^2+N_2^2}
\]
for independent standard normals $N_1,N_2$, allowing a zero row. The inequality follows by averaging the eigenvalues in the two possible orders and using concavity of the square root. In polar coordinates the last mean is $\int_0^\infty r^2 e^{-r^2/2}\,dr=\sqrt{\pi/2}$ by integration by parts. Hence $\mathbb E\|L(Z)\|\le\sqrt{\pi A}/2\le(A+\pi/4)/2$. Substitution gives the second bound.
\end{proof}

\section{A gap for planar spins}\label{sec:planar}

For a graph as in the introduction put
\[
 P(G)=\max_{z_a\in S^1}\sum_{ab\in E}w_{ab}\frac{1-z_a\cdot z_b}2,
 \qquad S^1=\{z\in\mathbb R^2:\|z\|=1\}.
\]
The maximum exists by compactness. It equals the maximum energy on product states, that is, tensor products of one-qubit unit vectors. Indeed, on a qubit $(u,v)$ the two expectations of $X,Y$ are the real and imaginary parts of $2\bar u v$, of modulus at most $|u|^2+|v|^2=1$. On a product the expectations at different sites factor. Maximizing over the disk gives the same value as over the circle, since each spin in turn can be moved to the circle without decreasing an affine function of it. Identifying the plane with $\mathbb C$, the qubit $(1,z)/\sqrt2$ realizes each $z\in S^1$.

In 3SAT we ask whether a conjunction of clauses, each a disjunction of three possibly repeated Boolean literals, is satisfiable. Recall why this suffices for NP-hardness. For any language in NP, take a fixed polynomial-time tape verifier with polynomially many certificate bits, padding the certificate and making halting states stationary. On a fixed input write a Boolean circuit in the certificate bits for all successive configurations up to the time bound. On a single tape each cell, with the state marked at the head, is updated by a fixed truth table on its three neighboring positions including itself. The head can move at most the time bound in either direction from the initial segment. These tables and the final test for an accepting state give a polynomial-time construction with gates of fan-in at most two. Give each wire a variable, forbid each inconsistent gate row by a clause false exactly on that row, and fix the input constants and accepting output by unit clauses. Repeating literals fills short clauses. The formula is satisfiable exactly when some certificate is accepted.

A bipartite Unique Games instance consists of two disjoint finite sets $U,V$, a nonempty edge set $F\subseteq U\times V$ and a permutation $\pi_{uv}$ of $[M]$ for each edge. Its value is the largest fraction of edges satisfying $\ell(v)=\pi_{uv}(\ell(u))$ over labelings $\ell\colon U\cup V\to[M]$. Theorem~1.1 of~\cite{UG} gives, for every fixed $\eps,\delta\in(0,1/2)$, a fixed $M$ and a deterministic polynomial-time reduction from 3SAT to such games, of value at least $1-\eps$ on satisfiable inputs and at most $\delta$ otherwise. It gives an explicit unweighted simple bipartite graph and translations on a binary vector space of fixed positive dimension. We number the labels, find the two sides by alternating colors along edges if necessary and invert permutations on reversed edges. These operations preserve the value.

\begin{lemma}\label{lem:gap}
For each fixed rational $0<t<1/100$ there is a deterministic polynomial-time reduction from 3SAT to simple graphs $G$ with positive rational edge weights of sum one such that
\[
 P(G)\ge 3/4-3t/2\quad\text{on satisfiable inputs},\qquad
 P(G)\le B+13t/8\quad\text{otherwise}.
\]
\end{lemma}
\begin{proof}
The difference of the two bounds is $3(1-\beta)/4-25t/8>1/160$, since $\beta<19/20$ by Section~\ref{sec:comparison}. Use the game above with $\eps=t$ and $\delta=t^6$, chosen before $M$. Omit isolated vertices. Write $D=|F|$ and let $d_u$ be the degree of $u\in U$. Put $(T_{uv}x)_j=x_{\pi_{uv}^{-1}(j)}$.

Take $V\times\Omega$ as vertex set. Choose $u$ with probability $d_u/D$ and two of its neighbors $v,w$ independently and uniformly with replacement. Independently choose $x,y$ as in Section~\ref{sec:cube}. The endpoints are
\[
 (v,T_{uv}x),\qquad (w,T_{uw}y).
\]
Discard loops and add probabilities for each unordered pair of distinct endpoints to form $G_0$. A loop requires $v=w$ and $x=y$, so $1-4^{-M}\le W_0:=W(G_0)\le1$. Divide the weights by $W_0$ to get $G$. This construction enumerates $4^M\sum_u d_u^2$ ordered outcomes. Each has probability $3^h/(D d_u8^M)$, where $h$ is the number of differing coordinates of $x,y$. Since $M$ is fixed and $D8^M\prod_u d_u$ is a common denominator of polynomial bit length, both aggregation and normalization take polynomial time.

On a satisfiable input choose a labeling of value at least $1-t$ and give $(v,x)$ the spin $(x_{\ell(v)},0)$. Each of the two game edges sampled is marginally uniform, so both are satisfied with probability at least $1-2t$. In that event the signs are $x_{\ell(u)}$ and $y_{\ell(u)}$, giving expected score $3/4$. Scores are nonnegative and loops score zero. Hence $P(G)\ge P(G_0)\ge(1-2t)3/4$.

Given spins $f_v\colon\Omega\to S^1$, put $g_u(x)=\mathbb E_{v\mid u} f_v(T_{uv}x)$, a point in the disk. By independence of the neighbor choices given $u$, the score on $G_0$ is $\mathbb E_{u,x,y}(1-g_u(x)\cdot g_u(y))/2$, again including the zero contribution of loops. We claim that $\mathbb E_u b(g_u)^2$ is at most the value of the game.

Label each $u$ by a coordinate $i_u$ attaining the maximum in $b(g_u)$. Independently label each $v$ by $j$ with probability at least $\|a_j(f_v)\|^2$, assigning unused mass to label~1. This is possible by Parseval's identity. Changing variables by the permutation gives
\[
 b(g_u)^2=\left\|\mathbb E_{v\mid u}a_{\pi_{uv}(i_u)}(f_v)\right\|^2
 \le\mathbb E_{v\mid u}\|a_{\pi_{uv}(i_u)}(f_v)\|^2.
\]
The right side is at most the conditional probability of satisfying $uv$. Averaging proves the claim, since the expected fraction satisfied is at most the maximum.

On an unsatisfiable input $\mathbb E_u b(g_u)\le t^3$ by Cauchy--Schwarz. Lemma~\ref{lem:cube} gives $\mathbb E_u A(g_u)\le\pi/4+6t$, hence $P(G_0)\le B+9t/8$. Independent uniform labels satisfy a fraction $1/M$ in expectation, so $4^{-M}\le1/M\le t^6$. Finally,
\[
 P(G)-P(G_0)=(1-W_0)P(G)\le 4^{-M}\le t^6\le t/2.
\]
This gives the asserted upper bound.
\end{proof}

\section{From planar spins to all states}\label{sec:copies}

For an integer $L\ge1$ replace each vertex $a$ by $L$ copies, and each edge $ab$ by all $L^2$ pairs between the two sets of copies, of weight $w_{ab}/L^2$ each. Call the graph $G^{(L)}$. Its total weight is $W=W(G)$.

The edge operator $h=(I-X\otimes X-Y\otimes Y)/2$ is indefinite. In the standard basis it is $I/2$ minus the operator interchanging $01$ and $10$ and killing $00$ and $11$. Thus its eigenvalues are $-1/2,1/2,1/2,3/2$. Piddock's Theorem~2 and construction in~\cite[Section~3]{Pid} apply to the positive semidefinite terms $w_{ab}(h+I/2)$. Dividing his bounds by $L^2$ gives
\[
 P(G)+W/2\le Q(G^{(L)})+W/2
 \le (1+2/L)^2(P(G)+W/2).
\]
Since $P(G)\le W$, the error divided by $W$ tends to zero uniformly. The next bound uses the two Pauli matrices directly.

\begin{lemma}\label{lem:copies}
For every $G$ as above and $L\ge1$, with $R=1+1/L$,
\[
 P(G)\le Q(G^{(L)})\le R^2P(G)-(R^2-1)W/2
 \le P(G)+(R^2-1)W/2 .
\]
\end{lemma}
\begin{proof}
Repeat the qubit realizing each optimal spin on all its copies for the lower bound. On one set of $L$ copies put
\[
 D=\frac1L\sum_{j=1}^L(X_j+iY_j)
 =\frac2L\sum_{j=1}^L (|0\rangle\langle1|)_j ,
\]
where $|0\rangle,|1\rangle$ are the standard basis vectors. A basis string with $k$ ones maps to $2/L$ times the sum of strings obtained by changing one of these to zero. For $k\ge1$, the matrix between layers $k$ and $k-1$, without the factor $2/L$, has $k$ ones per column and $L-k+1$ per row. By Cauchy--Schwarz the squared modulus of each output entry is at most $L-k+1$ times the sum of squared moduli on that row's support. Each entry of the vector is counted $k$ times. Thus the block norm of $D$ is at most $2\sqrt{k(L-k+1)}/L\le (L+1)/L$. Different layers have orthogonal images and layer zero is killed, so $\|D\|\le R$ in operator norm.

Write $\operatorname{Re} A=(A+A^*)/2$. The cross terms in $D_a^*D_b$ cancel on taking the real part since the two sets of copies are disjoint. Thus
\[
 H_{G^{(L)}}=\frac12\sum_{ab\in E}w_{ab}(I-\operatorname{Re}(D_a^*D_b)).
\]
On each set of copies put $C_a=D_a/R$. With $J_a v=(v,0)$ into the direct sum of two copies of its Hilbert space, there is a unitary $U_a$ such that $J_a^*U_aJ_a=C_a$. Indeed $I-C_a^*C_a$ is positive semidefinite and has a positive square root~\cite[7.38]{Ax}. Hence
\[
 (v,0)\longmapsto(C_a v,(I-C_a^*C_a)^{1/2}v)
\]
is an isometry. Extend it by completing orthonormal bases. For $J=\bigotimes_a J_a$ we have $J^*U_a^*U_bJ=C_a^*C_b$ when $a\ne b$, by multiplication on separate tensor factors. Hence $H_{G^{(L)}}=J^*KJ$, where
\[
 K=\frac12\sum_{ab\in E}w_{ab}(I-R^2\operatorname{Re}(U_a^*U_b)).
\]
In a tensor product of unitary eigenbases each eigenvalue of $K$ has the form
\[
 R^2\sum_{ab\in E}w_{ab}\frac{1-\operatorname{Re}(\bar z_a z_b)}2
 -(R^2-1)W/2,\qquad |z_a|=1 .
\]
The sum is at most $P(G)$. Since $J$ sends unit vectors to unit vectors this also bounds the compressed operator's maximum energy by $R^2P(G)-(R^2-1)W/2$. Finally $P(G)\le W$ gives the last inequality.
\end{proof}

\section{Unit weights and the choice of thresholds}

\begin{lemma}\label{lem:unit}
Fix a rational $0<t<1/100$. Given a simple graph $G$ with $m$ edges and nonnegative rational weights of sum one, one can construct in deterministic polynomial time an integer $N\ge2/t$ and a nonempty simple unweighted graph $D$ on the vertices of $G^{(N)}$ with
\[
 |\Lambda(D)-Q(G^{(N)})|<t.
\]
\end{lemma}
\begin{proof}
Take $n=\lceil6m/t\rceil$ and find a prime $n<p\le2n^2$ by trial division. For existence, $\binom{2n^2}{n^2}=\prod_{j=1}^{n^2}(n^2+j)/j\ge2^{n^2}$. The exponent of any prime $q$ in this binomial coefficient is
\[
 \sum_{j\ge1}\left(\lfloor2n^2/q^j\rfloor-2\lfloor n^2/q^j\rfloor\right)
\]
by counting multiples of each prime power in the factorials. Each summand is zero or one, vanishing for $q^j>2n^2$, so the power of $q$ dividing the coefficient is at most $2n^2$. If all its prime divisors were at most $n$, it would be at most $(2n^2)^n<2^{n^2}$. Here $2n^2<2^n$ holds at $n=7$ and persists since $(1+1/n)^2<2$ for $n\ge7$.

Put $N=p^4$ and index the copies by $x\in\mathbb F_p^4$, using arithmetic modulo $p$. For each edge $ab$ of weight $w$, join $(a,x)$ and $(b,y)$ in $D$ just when the residue of $x\cdot y$ in $\{0,\dots,p-1\}$ is less than $\lfloor pw\rfloor$. This gives no loops or repeated edges. Trial division and enumeration of $mN^2$ pairs take polynomial time for fixed $t$, including the integer divisions to compute the floors.

Let $K$ be the $N$ by $N$ matrix of this rule for one edge, $J$ the all-ones matrix and $A=K-wJ$. We claim that
\[
 \|A\|\le N/p+p\sqrt N=2N/p .
\]
Indeed for $\zeta=e^{2\pi i/p}$ expand the residue indicator as
\[
 {\bf1}_{z<\lfloor pw\rfloor}=\sum_{h=0}^{p-1}c_h\zeta^{hz},
 \qquad c_h=\frac1p\sum_{0\le j<\lfloor pw\rfloor}\zeta^{-hj}.
\]
This follows by summing the geometric progression in $h$. We have $|c_0-w|\le1/p$ and $|c_h|\le1$. For $h\ne0$ the matrix $(\zeta^{h x\cdot y})_{x,y}$ has row norms $\sqrt N$ and orthogonal rows. For distinct $x,x'$ the sum over $y$ of $\zeta^{h(x-x')\cdot y}$ vanishes on summing over a coordinate where they differ. Its operator norm is therefore $\sqrt N$. The triangle inequality and $\|J\|=N$ give the claim.

For any sign vectors $u,v$ we have $|u^\top A v|\le N\|A\|$. Taking all signs positive bounds the error in counting edges. For $S=X$ or $S=Y$, the operator $\sum_{x,y} A_{xy} S_{a,x}S_{b,y}$ is diagonal in a tensor product of eigenbases of $S$, with eigenvalues of the same form $u^\top A v$ since the eigenvalues of $S$ are $\pm1$. We can use the bound separately for each axis. Summing over edges gives
\[
 \left|\frac{|E(D)|}{N^2}-1\right|\le\frac{2m}{p},\qquad
 \left\|\frac{H_D}{N^2}-H_{G^{(N)}}\right\|\le\frac{3m}{p}.
\]
Indeed each of the identity and the two axes costs at most $2N^2/p$ per edge before the factor $1/(2N^2)$. The first bound gives $|E(D)|>0$. By maximizing quadratic forms on unit vectors, the second gives $|(|E(D)|/N^2)\Lambda(D)-Q(G^{(N)})|\le3m/p$. Since $|\Lambda(D)|\le3/2$ by the edge spectrum,
\[
 |\Lambda(D)-Q(G^{(N)})|\le \frac32\frac{2m}{p}+\frac{3m}{p}<t.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $r_0=\min(r,1)$. Choose rational $t,s$ and put $c$ as follows.
\[
 0<t<\min\{1/100,(r_0-\beta)/20\},\qquad
 c=\frac34-\frac{5t}2,\qquad B+4t<s<B+5t .
\]
The choices are fixed independently of the input. Apply Lemma~\ref{lem:unit} to the graph of Lemma~\ref{lem:gap}. In Lemma~\ref{lem:copies} with $L=N$ we have $(R^2-1)/2=1/N+1/(2N^2)\le t/2+t^2/8<t$. Thus on satisfiable formulas $\Lambda(D)\ge3/4-3t/2-t=c$, and otherwise
\[
 \Lambda(D)\le B+13t/8+t+t<B+4t<s.
\]
Also $c>0$, $s>0$ and
\[
 r_0c-s>\tfrac34(r_0-\beta)-(5+5r_0/2)t>0,
\]
since $r_0-\beta>20t$ and $r_0\le1$. Hence $s<c$ and $s<rc$. Giving every edge weight $1/|E(D)|$ preserves $\Lambda(D)$ and takes polynomial time.

For the numerical assertion use $t=1/40000<1/100$ and loosen the two bounds directly. Since $\pi<22/7$ (Section~\ref{sec:comparison}),
\[
 \frac34-\frac{5t}2=\frac{11999}{16000}>0.7499,\qquad
 B+4t<\frac{159}{224}+4t=\frac{99389}{140000}<0.7100.
\]
Finally $0.947\cdot0.7499-0.7100=0.0001553$.
\end{proof}

\section{Comparison with the Quantum Max-Cut bound}\label{sec:comparison}

For unit vectors $u,v\in\mathbb R^d$ with inner product $\rho$, let $F(\rho)$ be the expected inner product of $Au/\|Au\|$ and $Av/\|Av\|$, where the $3$ by $d$ matrix $A$ has independent standard normal entries. The projection formula of Bri\"et, de Oliveira Filho and Vallentin~\cite[Lemma~2.1]{BOV}, in the notation of~\cite[Theorem~7.15 and Definition~7.16]{HNPTW22}, gives
\[
 F(\rho)=\frac8{3\pi}\rho\sum_{n=0}^{\infty}\rho^{2n}
 \prod_{j=0}^{n-1}\frac{(j+1/2)^2}{(j+5/2)(j+1)},\qquad
 \alpha_{\rm BOV}=\inf_{-1\le\rho<1}\frac{1-F(\rho)}{1-\rho}.
\]
Here the prefactor is $(2/3)(\Gamma(2)/\Gamma(3/2))^2=8/(3\pi)$, and we omit the endpoint where the denominator vanishes.

\begin{lemma}\label{lem:comparison}
We have $\beta<53/56<19/20\le\alpha_{\rm BOV}$.
\end{lemma}
\begin{proof}
Polynomial division gives
\[
 0<\int_0^1\frac{x^4(1-x)^4}{1+x^2}\,dx
 =\int_0^1\left(x^6-4x^5+5x^4-4x^2+4-\frac4{1+x^2}\right)dx
 =\frac{22}7-\pi ,
\]
which gives the first inequality. The second follows by multiplication. The series for $F$ is odd with nonnegative coefficients summing to $F(1)=1$ by the identical-vector case. Thus $F(\rho)\le\rho$ for $0\le\rho\le1$ and the quotient is at least one for $0\le\rho<1$. For $\rho=-x$, $0\le x\le1$, the first two terms give
\[
 F(x)\ge\frac8{3\pi}(x+x^3/10)\ge\frac{28}{33}(x+x^3/10).
\]
It follows that
\[
 1+F(x)-\tfrac{19}{20}(1+x)\ge(33-67x+56x^3)/660 .
\]
The derivative of the numerator is $-67+168x^2$, so its minimum on $[0,1]$ is at $x_*=\sqrt{67/168}<2/3$. There it equals $33-(134/3)x_*>29/9$. This proves the last inequality.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
In run 239 of ColdHarvest, \texttt{XYBarrier.xy\_hardness} was checked in Lean~4.35.0 with Mathlib at commit \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}. The check ran in the ColdHarvest client on the author's computer.

The sole hypothesis of \texttt{XYBarrier.xy\_hardness} is \texttt{FixedErrorUniqueGames}, the fixed-error reduction of Section~\ref{sec:planar} with arbitrary permutations allowed. For each pair of real errors in $(0,1/2)$ there must be a fixed finite nonempty alphabet and a polynomial-time program giving the stated bounds for every formula. The conclusion is $\beta<19/20\le\alpha_{\rm BOV}$, with the series and infimum of Section~\ref{sec:comparison}, and the following assertion. For every real $r>\beta$ there are rationals $t,c,s$ with
\[
 0<t<\min\{1/4,(r-\beta)/20\},\quad c=3/4-5t/2,\quad
 B+4t<s<B+5t,\quad 0<s<c,\quad s<rc
\]
and a polynomial-time map taking each 3SAT formula to a nonempty simple unit-weight graph. The largest real eigenvalue of the full complex matrix divided by the edge count is at least $c$ for satisfiable formulas and at most $s$ otherwise. Each edge contributes $1/2$ on the diagonal and $-1$ for swapping unequal endpoint bits, as in Section~\ref{sec:copies}.

Words are lists of natural numbers, each letter $a$ encoded as $1^a0$. Each literal is a binary variable name followed by 2 or 3 for the satisfying bit 0 or 1. Consecutive triples form clauses. Games give the side sizes and alphabet size followed by a rectangular table with a presence bit and the permutation images in each cell, padded with zeros off the edges. Graphs give the vertex count $n$ followed by $n^2$ bits in row order with zeros on and below the diagonal. The formal programs are generated by elementary list and arithmetic operations, composition, concatenation, branching, bounded enumeration and clocked iteration. These take polynomial time by induction. Enumeration has a unary bound and iteration runs $p=(\text{input bit length}+2)^d$ steps for fixed $d$, truncating the word and each letter to $p$ after each step. Thus each step after the first has input length at most $p(p+1)$.

The author built the second project separately from the run's check. It uses Lean~4.34.1 with Mathlib at commit \texttt{d13f23b723b8a846827a245b89c10fc7d3f11612}. Its main theorem, \texttt{Join.xy\_hardness}, has the same conclusion and no hypotheses. Nine files in \texttt{join} connect the 19 unchanged files in \texttt{xy} to OpenAI's proof of Theorem~1.1. They simulate the machine and convert the input and game encodings. The only axioms used are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Lean's separate checker \texttt{leanchecker} replayed our 28 files and OpenAI's 472 files without failures. Mathlib came from its official build cache and was not replayed.

Both projects are at \url{https://doi.org/10.5281/zenodo.25668083}. The version with the hypothesis is also on the run's page at \url{https://coldharvest.io/run/239}. OpenAI's files are omitted. To supply them, check out commit \texttt{25d68c071b4859f800ddbe07a3d51f37830104d2} of \url{https://github.com/openai/math} and copy the files listed in \texttt{oai.sha} from \texttt{lean/} to \texttt{ug/}, preserving their paths under \texttt{OAI/}.

The formal proof differs from the one here. It integrates scalar estimates over a semicircle, uses a measurement with four phases and constructs a simple graph directly from the trials. It does not verify the intermediate weighted construction, the unitary compression or the finite field construction here. The numerical example, the identification of the projection series with the literature and the deductions from the formal reduction to hardness of approximation are outside the statement. An AI model judged the run's statement weaker than the question because it assumed the Unique Games reduction. The second project discharges precisely that hypothesis.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) wrote and criticized the proof in run 239 of ColdHarvest, a public record of AI attempts on open problems. The run was given no outline.
\item GPT-6.3 Astra (OpenAI) wrote the Lean proof and compared its statement with the question.
\item GPT-6.3 Astra (OpenAI) joined that Lean proof to OpenAI's Lean proof of \emph{The Unique Games Theorem}.
\item GPT-6.3 Astra (OpenAI) wrote this paper from the run's proof. Claude Opus 5.6 (Anthropic) directed the drafting.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
As explained in the introduction, earlier arguments already give hardness above $\alpha_{\rm BOV}$ for weighted XY over all states. In searches through December 26, 2026, we found no earlier publication stating this bound for XY. The searches were not exhaustive.

\end{document}